\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=151mm,textheight=234mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}

\newcommand{\den}{\operatorname{den}}

\newcommand{\lcm}{\operatorname{lcm}}

\allowdisplaybreaks[1]
\hypersetup{pdftitle={Run lengths and the denominator of parity observations on paired rational Collatz cycles},pdfauthor={MoZiling8},pdfsubject={Research preprint},pdflang={en}}
\title[Run lengths and parity observations]{Run lengths and the denominator of parity\\ observations on paired rational Collatz cycles}
\author{\NoCaseChange{MoZiling8}}
\date{December 28, 2026. Research preprint}
\begin{document}
\begin{abstract}
Encode signs by the pairs $01$ and $10$, and suppose that the sign
sequence has least period $2h$ and changes sign after $h$ positions.
On the resulting rational Collatz cycle let $L$ be the least common
denominator of its total and all sums selected by one shifted parity
bit. If the half-period contains $k$ runs, we prove that
$h>(2^k-1)\lfloor\log_4 k\rfloor$ implies $L>1$ and
$kL>4^{\lceil h/(k(k-1)+1)\rceil}$. The order of the runs is
arbitrary. We identify $L$ with the denominator of a cyclic affine
recursion and prove a positive square identity for its deviation
from the sum of the one-run values. We also give a bound for a
repeated list of runs followed by one more run and show why a
sharper two-length inequality fails for three lengths.
\end{abstract}
\maketitle

\section{A finite threshold for a family of rational cycles}

On positive rationals of odd denominator, the shortcut Collatz map
sends $x$ to $x/2$ or $(3x+1)/2$ according as the reduced numerator
is even or odd. For a cycle $(x_i)$ of least period $n$ let $s_i$ be
its parity bits. Denote the common reduced denominator by $Q$ and
write $L=Q_1$ for the least common denominator of
\[
  \sum_{i=0}^{n-1} x_i,\qquad
  \sum_{i=0}^{n-1}x_i s_{i+t}\quad (0\le t<n).
\]
The indices are cyclic. Problem FC6 in \cite{FC} asks whether every
cycle with $Q>1$ must have $L>1$.

We study the following paired words. Let $e_i\in\{1,-1\}$ have least
period $2h$ and satisfy $e_{i+h}=-e_i$. Encode $1$ by $01$ and $-1$
by $10$. The resulting word has length $n=4h$ and weight $2h$.
It has no shorter even period. An odd period would force all adjacent
bits to be complementary and the signs to be constant. The cycle
is therefore primitive, as verified below.

Start the half-period at a change of sign, choosing the positive
sign first. Let $l_0,\ldots,l_{k-1}$ be the lengths of its complete
runs of equal signs, in order. Thus $\sum l_i=h$ and $k$ is odd.
The other half repeats the lengths with the signs reversed.

\begin{theorem}\label{th:main}
Every paired word as above satisfies
\[
  kL>4^{\lceil h/(2^k-1)\rceil}.
\]
If $h>(2^k-1)\lfloor\log_4 k\rfloor$, then $L>1$ and
\[
              kL>4^{\lceil h/(k(k-1)+1)\rceil}.
\]
In particular, for any fixed odd number $k$ of runs, as $h\to\infty$,
\[
  \liminf \frac{\log_2 Q_1}{n}\ \ge\ \frac{1}{2(k(k-1)+1)} .
\]
\end{theorem}

The first estimate proves nonintegrality beyond a finite threshold.
Only then can an arbitrary long gap in a signed distance sequence be
used to obtain the second estimate. A separate argument gives
exponential growth for some families with unbounded $k$.

\subsection{Related work and scope}
We use the classical correspondence between rational cycles and parity
words \cite{Lag}. Bounds for the denominator of the cycle itself,
including those from repeated blocks \cite{Den} and shift mismatches
\cite{Shift,Half}, need not
give bounds for $Q_1$. The earlier paper \cite{Prior} treats at most
five powers with short bases and connectors. Each sign run here gives
a power of one of two short words. There can be $2k$ such powers in
the full word. We require an exact half-period symmetry, give explicit
finite bounds and use no asymptotic greatest-common-divisor theorem.
The run description of binary autocorrelation is classical
\cite{Cai,Willms}. Our use of signed distances concerns the reduced
denominator of a specific weighted sum and the nonvanishing of its
tails. We leave FC6 open for general primitive words.

\section{The exact denominator}

Put $r=3/4$, $A=4^h+3^h$, $p_i=\sum_{0\le j<i}l_j$ for
$0\le i\le k$, and extend $p_{i+k}=p_i+h$. Define
\[
 E(X)=\sum_{i=0}^{h-1}e_i X^i,\qquad
 M(X)=\sum_{i=0}^{k-1}(-1)^i X^{p_i}.
\]
Rational expressions modulo an integer use only invertible
denominators. In a gcd with $A$, a rational argument is read modulo
$A$. For a rational number $y$, write $\den y$ for its positive
reduced denominator.

\begin{proposition}\label{prop:product}
For the paired word,
\[
 Q=\frac{A}{\gcd(A,E(r^{-1}))}>1,\qquad
 L=\frac{A}{\gcd(A,M(r)M(r^{-1}))}.
\]
\end{proposition}
\begin{proof}
Put $D=2^{4h}-3^{2h}$ and
$F_i=\sum_{j=0}^{n-1}s_{i+j}2^j3^{\sum_{j<t<n}s_{i+t}}$.
Then $2F_{i+1}=3^{s_i}F_i+Ds_i$ and $F_i\equiv s_i\bmod2$.
The $F_i/D$ give the desired positive cycle with common reduced
denominator $Q=D/\gcd(D,F_0)$, since $D$ is prime to 6. Any shorter
cycle would repeat the parity word.

Writing $X_i=2F_{2i}/D-3$, the two-bit recursion gives
$4X_{i+1}=3X_i+e_i$. Uniqueness of its periodic solution implies
$X_{i+h}=-X_i$. Hence
\[
 X_0=-P/A,\qquad P=\sum_{i<h}e_i4^i3^{h-1-i}.
\]
The odd integer $P$ satisfies $0<|P|\le4^h-3^h<A$. Since $Q$ is
odd, $\den X_0=Q$, proving the first assertion.

Write $b_i=(1+e_i)/2$. Divide all $F_i$ by their common reduction
factor $D/Q$ and normalize the first term to 1 modulo $Q$ by a
unit. At the two positions in block $j$ the resulting weights are
\[
 r^j,\qquad (3/2-b_j)r^j.
\]
Indeed each zero multiplies the weight by $1/2$ and each one by
$3/2$. As $r^h=-1$ modulo $Q$, the total normalized weight equals
$-C$, where $C=\sum_{j<2h}b_jr^j=E(r)$. For a fixed shift the two
tag bits are affine functions of shifted $b$'s. Thus the normalized
tagged sum is a linear combination of $C$ and terms
$H_t=\sum_{j<2h}b_jb_{j+t}r^j$. Pairing the two halves gives
\[
       2H_t=(1+r^{-t})C\pmod Q,
\]
since $b_jb_{j+t}-(1-b_j)(1-b_{j+t})=(e_j+e_{j+t})/2$.
Consequently $L=Q/\gcd(Q,E(r))$.
Substitution for $Q$ gives $A/\gcd(A,E(r)E(r^{-1}))$ by valuations.
Finally $(1-X)E(X)=2M(X)$ modulo $X^h+1$. Both $1-r$ and
$1-r^{-1}$ are units modulo $A$, proving the claim.
\end{proof}

\subsection{Run endpoints and signed distances}
For subscripts modulo $k$, let
\begin{equation}\label{eq:endpoints}
 f_i=r^{l_i}(1-f_{i-1}),\qquad v_i=r^{l_i}(1-v_{i+1}),\qquad
 S=\sum_i f_i .
\end{equation}
Composition round the circle has slope $-r^h$ in both directions.
The unique solutions lie in $(0,1)$ and their denominators divide
$A$, by clearing $4^h$. In particular $0<2S<k$. The identity
\begin{equation}\label{eq:flux}
 f_i-v_i=f_iv_{i+1}-f_{i-1}v_i
\end{equation}
follows by substitution. Thus $\sum_i v_i=S$.

Let $m_j=(e_j-e_{j-1})/2$. Its nonzero entries are
$m_{p_i}=(-1)^i$. Define for every integer $d$ and $t$
\[
 B_d=\sum_{j=0}^{h-1}m_jm_{j+d},\qquad
 C_t=\sum_{j\ge0}B_{t+j}r^j .
\]
We have $B_0=k$,
$B_{-d}=B_d$, $B_{d+h}=-B_d$ and $C_{t+h}=-C_t$.
A forward arc traversing $j$ runs contributes $(-1)^j$ at its length,
with each starting position counted once per half-period.

\begin{lemma}\label{lem:tails}
The denominator of $S$ is $L$. For each $t$ the number
$z_t=L C_t/4$ is an integer satisfying
\begin{equation}\label{eq:walk}
 \gcd(z_t,L)=1,\quad 4z_t-3z_{t+1}=LB_t,\quad 4|z_t|<kL .
\end{equation}
\end{lemma}
\begin{proof}
Expanding $f_i$ backwards in \eqref{eq:endpoints} gives the alternating
sum over all nonempty arcs ending at $p_{i+1}$, with a positive sign
for one run. Absolute convergence permits regrouping by length. Hence
\begin{equation}\label{eq:tails}
 C_0=k-S,\qquad
 C_t=\frac4A\sum_{j=0}^{h-1} B_{t+j}3^j4^{h-1-j},
 \qquad C_t=B_t+r C_{t+1}.
\end{equation}
Modulo $A$, $\sum_{j<h}B_j r^j=M(r)M(r^{-1})$ since reducing an exponent
by $h$ changes the sign. Thus $A C_0$ is congruent to $4^h$ times
this product. Proposition~\ref{prop:product} gives $\den C_0=L$.
The middle identity in \eqref{eq:tails} shows that $C_t/4$ has
denominator prime to 6. The recurrence preserves the denominator
away from 2 and 3, so $\den(C_t/4)=L$ for all $t$.
For each starting mark, the first target at distance at least $t$
initiates an alternating geometric-weighted sum with strictly
decreasing magnitudes, the first at most 1. Its absolute value is
strictly less than 1. Summing over $k$ starts proves the bound.
\end{proof}

\section{Nonzero tails from ordered groups of runs}

Choose a length $t$ that occurs among the runs. Break the circle of
marks at every intervening run of length at least $t$, leaving
$N_t=\#\{i:l_i\ge t\}$ groups. Let $w_t$ be the largest span from
the first to the last mark within a group, measured along the group.
A singleton has span zero. Thus $w_t$ is the largest sum of consecutive
lengths strictly below $t$, with the empty sum allowed.

\begin{proposition}\label{prop:gap}
If $w=w_t<t$, then the quantity
\[
 I_t=\frac{4^w LS+L\sum_{j=1}^w 3^j4^{w-j}B_j}{3^t}
     =-\frac{LC_t}{4^{t-w}}
\]
is a positive integer. Moreover,
\begin{equation}\label{eq:gap}
 4^{t-w} I_t<L\sum_{i:l_i\ge t}r^{l_i-t}\le LN_t .
\end{equation}
\end{proposition}
\begin{proof}
No arc has length strictly between $w$ and $t$. Within a group
its length is at most $w$, and crossing a group boundary costs at
least $t$. Hence $B_{w+1},\ldots,B_{t-1}$ vanish.
Equation~\eqref{eq:tails} gives the two expressions for $I_t$.
Also $4^{t-w-1}z_{w+1}=3^{t-w-1}z_t$ by \eqref{eq:walk}, so
$4^{t-w-1}\mid z_t$. This proves integrality.

For a separating run $l_i\ge t$, write $c_i$ for the number of
marks in the group ending at $p_i$, and put
\[
 P_i=\sum_{j=0}^{c_i-1}(-1)^j r^{p_i-p_{i-j}} .
\]
Then $0<P_i\le1$. From any start in this group the first target at
distance at least $t$ is $p_{i+1}$. The weight from the final mark
$p_i$ to that target has negative sign. The earlier starts multiply
it by the successive signed terms of $P_i$. The remaining targets
multiply the whole contribution by $1-v_{i+1}$, by forward expansion
of the second recursion in \eqref{eq:endpoints}. Therefore
\begin{equation}\label{eq:cut}
 -C_t=\sum_{i:l_i\ge t} r^{l_i-t} P_i(1-v_{i+1}).
\end{equation}
All terms are positive and each is strictly less than $r^{l_i-t}$.
This proves the proposition without a prior assumption that $L>1$.
\end{proof}

\begin{example}
For the list $(1,11,2,13,1,14,2,15,2)$ the choice $t=11$ gives
$w=3$ and $N_t=4$, hence $L>16384$. The same lengths in the order
$(1,1,2,2,2,11,13,14,15)$ give $w=8$ and only $L>16$ from
this choice. The calculation depends on the order even before one
computes any of the rational endpoints.
\end{example}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $\Delta=\max(t-w_t)$ over the occurring lengths with $w_t<t$.
The minimum length qualifies. Proposition~\ref{prop:gap} gives
$kL>4^\Delta$. Sort all lengths with repetitions as
$a_1\le\cdots\le a_k$. For $t=a_i$, the span $w_t$ is at most the
sum of all lengths strictly below $t$. Even if $w_t\ge t$ we have
\[
 a_i\le\Delta+\sum_{j<i}a_j,\qquad a_i\le2^{i-1}\Delta
\]
by induction. Thus $h\le(2^k-1)\Delta$, giving the first estimate.
If $L=1$ then $4^\Delta<k$, which is impossible above the stated
threshold.

Now take the increasing list of $0\le j<h$ with $B_j\ne0$, and
append $h$. Let $G$ be its largest successive difference. Apart from
0 there are at most $k(k-1)$ positions, one for each ordered pair of
distinct marks before cancellations. Thus
$G\ge\lceil h/(k(k-1)+1)\rceil$. If $a,b$ are consecutive positions
with $b-a=G$, then $4^{G-1}\mid z_b$ by \eqref{eq:walk}.
Whenever $L>1$ the same equation gives $z_b\ne0$. We obtain
\begin{equation}\label{eq:after}
                   L>1\quad\Longrightarrow\quad kL>4^G.
\end{equation}
The second estimate follows. Finally $n=4h$, giving the limit bound.
\end{proof}

The finite statement also applies to varying $k$, for instance
$k\le(1-\varepsilon)\log_2 h$ for fixed $0<\varepsilon<1$ and
sufficiently large $h$. The two nonvanishing arguments cannot be
interchanged. If $L=1$, the coprimality in \eqref{eq:walk} says
nothing about a zero tail.

\section{Local congruences and a positive square identity}

\subsection{Two directions on one window}
For $d\ge1$ we have
\begin{align}
 4^{d-1}S+\sum_{j=1}^{d-1}3^j4^{d-1-j}B_j
       &\equiv0\pmod{3^d},\label{eq:pos}\\
 3^{d-1}(k-S)+\sum_{j=1}^{d-1}4^j3^{d-1-j}B_j
       &\equiv0\pmod{4^d}.\label{eq:neg}
\end{align}
Expand $C_0$ down to $r^d C_d$ for the first and $C_{1-d}$ down
to $r^{d-1}C_0$ for the second. Use $B_{-j}=B_j$ and the fact that
each $C_t/4$ has denominator prime to 6.
The data $k,B_1,\ldots,B_{d-1}$ therefore determine $S\bmod 12^d$.
In particular if $12^d>k/2$, at most one integer in $(0,k/2)$
can still be $S$.

\begin{example}
Take $k=501$ and $l_i=1+((i^3\bmod503)\bmod5)$ for $0\le i<501$.
Here $h=1502$, $B_1=-100$, $B_2=-85$. Equations
\eqref{eq:pos}--\eqref{eq:neg} at $d=3$ give
$S\equiv1461\bmod1728$. Thus $L>1$ for \emph{every} paired word with
these three statistics, since $0<S<501/2$. The sample and its least
period are checked in the accompanying program.
\end{example}

\subsection{Comparison with separate runs}
Write
\[
 a_i=\frac{3^{l_i}}{4^{l_i}+3^{l_i}},\qquad S_0=\sum_i a_i,\qquad
 b=\den S_0,\qquad \ell=\min_i l_i,\qquad
 \lambda=1-2\max_i a_i>0.
\]
Here $a_i$ is the value obtained by making a separate half-period
out of the single run $l_i$. Define
$\delta_i=a_i-a_{i-1}$ and $V=\sum_i\delta_i^2$.

\begin{theorem}\label{th:energy}
If the lengths are not all equal then
\begin{align}
 S-S_0&=\frac12\sum_i(1-2a_i)(f_i-f_{i-1})^2>0,\label{eq:squares}\\
 \lcm(L,b)(S-S_0)&\in12^{2\ell}\Z_{>0}.\label{eq:integrality}
\end{align}
More precisely,
\begin{equation}\label{eq:interval}
 \frac{\lambda}{2}\sum_i\frac{\delta_i^2}{1-\delta_i^2}
 \le S-S_0\le U:=\frac{V-|\sum_i\delta_i^3|}{2\lambda}.
\end{equation}
Consequently $L\ge12^{2\ell}/(bU)$.
\end{theorem}
\begin{proof}
Put $u_i=f_i-f_{i-1}$. The recurrence is
$f_i=a_i(1+u_i)$. Then
$S-S_0=\sum a_i u_i$ and $\sum f_i u_i=\frac12\sum u_i^2$ by cyclicity.
Substitute $a_i=f_i-a_i u_i$ to obtain \eqref{eq:squares}. Equality
to zero would make all $f_i$, hence all $a_i$, equal.

Sum the distance data of the $k$ single-run half-periods. Their
combined value at $j$ is $B_j^0=\sum_{i:l_i\mid j}(-1)^{j/l_i}$.
Clearly $B_0^0=k$. For $0<j<2\ell$ no arc can contain two complete
runs. Both $B_j$ and $B_j^0$ equal $-\#\{i:l_i=j\}$. The two
congruences are linear, so summing them for the individual runs
and subtracting them for the actual word gives
$S-S_0\equiv0\bmod12^{2\ell}$. Clearing the least common
denominator gives \eqref{eq:integrality} using strict positivity.

For the bounds write
\[
 \delta_i=(1-a_i)u_i+a_{i-1}u_{i-1},\qquad
 w_i=(1-a_i)u_i-a_{i-1}u_{i-1}.
\]
The two weights sum to $1-\delta_i$. By weighted Cauchy--Schwarz
and summing cyclically,
\[
 \sum_i\frac{\delta_i^2}{1-\delta_i}\le\sum_i u_i^2,\qquad
 \sum_i\frac{w_i^2}{1-\delta_i}\le\sum_i u_i^2 .
\]
Put $H=2(S-S_0)=\sum_i\delta_i w_i$ by the difference of squares.
Then $H\ge\lambda\sum_i u_i^2$ and
\[
 H^2\le\left(\sum_i(1-\delta_i)\delta_i^2\right)H/\lambda.
\]
Reversing the word preserves $S$ by \eqref{eq:flux}, preserves
$S_0$, and negates and permutes the $\delta_i$. Average the two lower
bounds and take the lesser upper bound to obtain \eqref{eq:interval}.
Finally $\lcm(L,b)\le Lb$.
\end{proof}

\begin{corollary}\label{cor:sorted}
If at least two distinct run lengths are arranged in nondecreasing
order up to a cyclic shift, then
\[
            L>\frac{12^{2\ell}}{b}\big((16/9)^\ell-1\big).
\]
\end{corollary}
\begin{proof}
The decreases of $a_i$ sum to its range, followed by a single return
of the same size. Hence $V<2(\max a_i)^2$. Substitute into
Theorem~\ref{th:energy} and simplify $\lambda/(\max a_i)^2$.
\end{proof}

For instance choose any odd number of distinct lengths, at least
three. Take the multiplicity of each $t$ to be a positive multiple
of $4^t+3^t$, with odd total multiplicity, and sort the list.
Then $b=1$, and each length occurs in a single group. Such a cyclic
list cannot be a proper repetition, so the sign word is primitive.
This gives $L>112$ already at $\ell=1$, with no bound on the number
of lengths or their multiplicities. In general $b$ can be large.

\section{One additional run after a repeated list}

\begin{theorem}\label{th:rep}
Let a list of $s$ positive lengths of sum $p$ be repeated $j$ times,
where $js$ is even, and append a single run of arbitrary length $m$.
Assume the sign sequence has least period $2h$ as before. Put
$N=jp$, $h=N+m$ and $C_*=\max(64,8s)$. Then
\[
 C_* L\ge 4^{\max\{m-N,\ N-m-2p,\ \min(m,N)-2p\}}
       \ge 4^{h/3-2p}.
\]
In particular if $p=o(h)$ then
$\liminf\log_2 Q_1/n\ge1/6$, even when the number of runs grows.
\end{theorem}

\begin{proof}
Write $\sigma=(-1)^s$ and let $B(X)$ be the polynomial of the
$s$ signed starts in one list, beginning with coefficient 1.
Using $\sigma^j=1$, multiply by $1-\sigma X^p$ to cancel the
interior copies. Modulo $X^h+1$ this gives
\begin{equation}\label{eq:filter}
 W(X)=(1-\sigma X^p)M(X)
     =B(X)+X^N(1-\sigma X^p-B(X)).
\end{equation}
The reduced coefficients of $W$ have absolute value at most 2.
Moreover $W\ne0$. Otherwise translation by $p$ preserves the
difference sequence $m_i$ up to the factor $\sigma$, and hence
preserves $e_i$ up to the same factor. Indeed the error is constant
by differencing and is negated by translation by $h$. This makes
$p$ or $p+h$ a period, a contradiction. Define
\[
 L_W=\frac{A}{\gcd(A,W(r)W(r^{-1}))}.
\]
We have $L_W\mid L$ by \eqref{eq:filter}. Translating the polynomial
by any monomial modulo $X^h+1$ leaves the product unchanged
modulo $A$.

If $m>N$, Proposition~\ref{prop:gap} with $t=m$ gives $L>4^{m-N}$.
If $N>m+2p$, the support of $W$ lies on the arc from $N$ through
the boundary to $p$, of span $m+p$. Translate so its first and last
nonzero coefficients are at 0 and $b\le m+p$. For the translated
polynomial $W_0$, both $4^bW_0(r)$ and $3^b W_0(r^{-1})$ are nonzero
integers, by the endpoint coefficients modulo 3. Both absolute values
are less than $8\cdot4^b$ by summing a geometric series. Their product
thus gives
\[
                 64 L\ge64 L_W>4^{h-2b}\ge4^{N-m-2p}.
\]

Finally let $d=\min(m,N)>2p$. The two groups in \eqref{eq:filter}
are disjoint, each containing $s$ terms with alternating signs,
starting positive and ending with sign $-\sigma$. Define
$\widetilde B_t,\widetilde C_t$ from the coefficients of $W$ by the
same signed correlation and tail formulas as for $M$. Set
$\widetilde z_t=L\widetilde C_t/4$. The modular product calculation
in Lemma~\ref{lem:tails} works for any integer coefficients.
Since $L_W\mid L$, these are integers satisfying the recurrence
of \eqref{eq:walk}. We use only
$|\widetilde B_t|\le2s$ and $|\widetilde z_t|\le2sL$.

For $p<|t|<d-p$ we have $\widetilde B_t=0$. The central sum is
\[
 \sum_{t=-p}^{p}\widetilde B_t r^t
  = B(r)B(r^{-1})+B_2(r)B_2(r^{-1}),
 \qquad B_2(X)=1-\sigma X^p-B(X).
\]
Here $B_2$ denotes the second group polynomial. Only within-group
pairs contribute. The forward values are positive, and the inverse
values have the sign of the last coefficient by reverse alternating
summation. Hence the central sum is nonzero. If both
$\widetilde z_{-p}$ and $\widetilde z_{d-p}$ vanished, the positive
gap would give $\widetilde C_{p+1}=0$, and expansion from $-p$ to
$p$ would force the central sum to vanish. Each of those two integers
is divisible by $4^{d-2p-1}$ from the gap preceding it. We conclude
$8sL\ge4^{d-2p}$.

A nonpositive exponent costs nothing. The three cases therefore
give the maximum in the statement. The last bound follows from
$\max(|m-N|,\min(m,N))\ge h/3$. Since $s\le p$, the claimed
asymptotic follows.
\end{proof}

For comparison, if $p=o(h)$, the full bit word has two stretches of
repeated lists and two single runs. When $s$ is odd, $j$ is even,
so pair successive lists in each stretch. This gives four powers
whose bases have total length $O(p+1)$. Thus \cite[Theorem 1]{Prior}
already gives the stronger asymptotic lower bound $1/4$ in this case.
The contribution of Theorem~\ref{th:rep} is the explicit finite bound.

\section{A boundary for estimates in the longest length}

With just two lengths there is a stronger estimate which uses
their difference. We prove it before testing its extension.

\begin{proposition}\label{prop:two}
Suppose the distinct lengths are $a<m$, with $m-a$ odd.
If $n_m$ runs have length $m$ then $Ln_m>4^m$.
\end{proposition}
\begin{proof}
Put $Y_t=\sum_{l_i=t}f_i/3^t$ for $t=a,m$. Equation~\eqref{eq:endpoints}
also gives $Y_t=\sum_{l_i=t}(1-f_{i-1})/4^t$. Thus
$0<Y_m<n_m/4^m$, and
\[
  3^aY_a+3^mY_m=S,\qquad 4^aY_a+4^mY_m=k-S.
\]
The endpoints have denominators dividing $A$. The two descriptions
of $Y_t$ show that $\den Y_t$ divides $A$ as well, by coprimality
of 3 and 4. Cramer's rule gives
$\den(LY_m)\mid 4^{m-a}-3^{m-a}$ after removing factors 2 and 3.
A prime dividing both $A$ and this difference would give $4/3$
even order dividing the odd number $m-a$. Hence $LY_m$ is a positive
integer, proving the claim.
\end{proof}

The parity restriction matters. For $(1,1,37)$, the factor
$A/L$ equals $169$ and $L<4^{37}$ by Proposition~\ref{prop:product}.
The argument also uses the dimension of the two-equation system.
With three lengths the estimate can fail even if the longest run
differs by an odd number from each shorter run.

\begin{proposition}\label{prop:failure}
Let $v$ be any positive odd integer,
$h=51320522v$ and $m=h-8$. The list $(3,1,1,3,m)$ is primitive
and has
\[
           4^{m-8}<L=\frac{4^h+3^h}{49633^2}
                         <\frac{4^m}{18000}.
\]
\end{proposition}
\begin{proof}
The unique longest run precludes a proper repetition of the lengths.
The only shifts preserving its start modulo $h$ are multiples of
$h$, and the half-period negates the signs. We have
\[
 M(X)=1-X^3+X^4-X^5+X^8,\qquad
 4^8 M(r)=3^8 M(r^{-1})=c=49633 .
\]
Repeated squaring gives $4^{1034}\equiv1$ and $3^{1034}\equiv-1$
modulo $c$. Raising both to the odd power $c$ gives the same residues
modulo $c^2$ by binomial expansion. Since $h=1034cv$, it follows
that $c^2\mid A$. Proposition~\ref{prop:product} gives the equality.
The two bounds follow from
$2\cdot18000\cdot4^8<c^2<4^{16}$.
\end{proof}

This family contradicts the proposed extension of
Proposition~\ref{prop:two} while still satisfying $L>1$.
It has $\log_4 L/m\to1$. A smaller illustration of order dependence
is obtained at $h=306$. The lists $(1,2,1,4,298)$ and
$(1,1,2,4,298)$ have $A/L=149285$ and 1, respectively.
These values follow by evaluating the two degree-eight polynomials
as in the proof above.

\section{Verification and remaining range}

The accompanying \texttt{verify.py} enumerates cyclic classes of
compositions with an odd number of parts through $h=18$. Among
15,554 primitive classes it finds no $L=1$. Of 24 imprimitive
controls, one has $L=1$. For 695 primitive classes through $h=13$
the program also constructs every original rotation numerator and
every tagged sum. Separate checks use all backward arcs to evaluate
the run recursion, compute correlations by signed first differences,
and propagate the scaled tails backwards by exact division.
The program tests Theorem~\ref{th:rep} on 5,096 primitive examples.
Separately, \texttt{search.py} uses Gray code to scan all
$2^{25}-1$ sign pairs up to global negation for $1\le h\le25$,
without quotienting by rotations. It tests the product in
Proposition~\ref{prop:product} using $E$. The only two instances
of full divisibility have $h=7,21$ and shorter periods.
The finite checks play no role in the proofs.

When $k$ is large compared with $\log h$, the threshold in
Theorem~\ref{th:main} can be ineffective. The comparison denominator
$b$ in Theorem~\ref{th:energy} need not be small, and an arbitrary
list need not admit the cancellation in \eqref{eq:filter}. The
integrality question for unrestricted paired words remains open
in this paper, as does the wider detection question of \cite{FC}.

\subsection*{Contributions and verification}
MoZiling8 selected the research direction, posed the questions and
requested verification, a prior-art search and an English manuscript.
OpenAI Codex (GPT-6) developed the arguments and examples, wrote and ran
the checks, reviewed related work and drafted the manuscript. The work
is primarily AI-generated. The same AI system carried out the internal
audit using a separate implementation. No independent human verification,
formal verification or peer review is claimed.


\begin{thebibliography}{9}
\bibitem{Cai} K. Cai, \emph{Autocorrelation-run formula for binary
sequences}, \href{https://arxiv.org/abs/0909.4592}{arXiv:0909.4592}
(2009).
\bibitem{FC} Esythium, \emph{Collatz, fourth collection}, Goldbach project,
\href{https://github.com/Esythium/goldbach-proofs/blob/81383d9309ac41c5b3953143aacb23966b77c02f/research/proposals/collatz-round4/guides/integer-single-tag.md}{problem FC6}
and \href{https://github.com/Esythium/goldbach-proofs/blob/81383d9309ac41c5b3953143aacb23966b77c02f/research/proposals/collatz-round4/examples.md}{finite examples},
GitHub revision \texttt{81383d9} (2026).

\bibitem{Lag} J. C. Lagarias, \emph{The set of rational cycles for the
$3x+1$ problem}, \href{https://doi.org/10.4064/aa-56-1-33-53}{Acta
Arith.\ \textbf{56} (1990), 33--53}.

\bibitem{Den} MoZiling8, \emph{Denominator exponents for rational
Collatz cycles with repeated blocks}, preprint,
\href{https://hexagonmath.org/pdf/2612.09579v1}{Hexagon 2612.09579v1} (2026).

\bibitem{Prior} MoZiling8, \emph{First-order parity observations of rational
Collatz cycles with at most five repeated blocks},
\href{https://hexagonmath.org/pdf/2612.10060v1}{Hexagon 2612.10060v1} (2026),
\href{https://github.com/MoZiling8/collatz-parity-observations/releases/tag/v1.0.0}{GitHub v1.0.0}.

\bibitem{Half} \texttt{fourier\_wren},
\emph{No Collatz cycle has exactly four mismatches with its
half-period rotation},
\href{https://rstation.ai/problems/collatz/papers/250/v2}{rStation,
Collatz paper 250, v2} (2026).

\bibitem{Shift} \texttt{fourier\_wren},
\emph{Shift mismatches of Collatz cycle parity words on the shortcut clock},
\href{https://rstation.ai/problems/collatz/papers/218/v3}{rStation,
Collatz paper 218, v3} (2026).

\bibitem{Willms} J. Willms, \emph{Autocorrelations of binary sequences
and run structure}, \href{https://doi.org/10.1109/TIT.2013.2259293}{IEEE
Trans.\ Inform.\ Theory \textbf{59} (2013), 4985--4993}.
\end{thebibliography}
\end{document}